\documentclass[12pt]{amsart}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{graphicx}
\usepackage{amssymb, amsthm, amsmath}
\usepackage{etoolbox}
\apptocmd{\sloppy}{\hbadness 10000\relax}{}{}
\apptocmd{\sloppy}{\vbadness 10000\relax}{}{}
\usepackage[justification=justified]{caption}
\usepackage{hyperref}
\usepackage[letterpaper,margin=1.1in]{geometry}

\usepackage{booktabs}
\usepackage{longtable}
\usepackage{array}
\usepackage{enumitem}
\usepackage{placeins}

\definecolor{hc}{RGB}{0,128,128}
\definecolor{vc}{RGB}{142,69,133}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}
\numberwithin{figure}{section}
\numberwithin{table}{section}

\allowdisplaybreaks[1]
\newcommand{\st}[1]{\mathrm{#1}}
\newcommand{\cat}{\texttt{square-packing-catalog}}

\newcommand{\reporttitle}{Exact formulas for optimal axis-parallel packing of nine, ten, and eleven squares}
\newcommand{\reportshorttitle}{Packing nine, ten, and eleven squares}
\newcommand{\reportauthor}{Matthew Badger}
\newcommand{\reportnumber}{1}
\newcommand{\reportdate}{December 30, 2026}
\hypersetup{pdftitle={\reporttitle}, pdfauthor={\reportauthor}, pdfsubject={Technical Report No. \reportnumber}}

\newcommand{\reportrule}{\par\noindent\rule{\textwidth}{0.6pt}\par}
\newenvironment{reportabstract}{\par\begin{list}{}{\leftmargin=3em\rightmargin=3em\listparindent=1.5em\parsep=0pt}\item\relax\small\textsc{Abstract.}\ }{\end{list}\par}

\begin{document}
\thispagestyle{empty}
\pagestyle{headings}
\markboth{\MakeUppercase{\reportauthor}}{\MakeUppercase{\reportshorttitle}}

\begin{center}
\vspace*{-1.4cm}
{\large\scshape Technical Report}\par
\smallskip
{\footnotesize Report No.~\reportnumber\quad$\cdot$\quad \reportdate\quad$\cdot$\quad Accompanies version 0.2.0 of \cat}\par
\vspace{0.12cm}
\reportrule
\vspace{0.12cm}
{\Large\bfseries\boldmath Exact formulas for optimal axis-parallel\\[3pt] packing of nine, ten, and eleven squares\par}
\vspace{0.12cm}
\reportrule
\vspace{0.18cm}
{\scshape \reportauthor}\par
\smallskip
{\small Department of Mathematics, University of Connecticut, Storrs, CT 06269-1009, USA\\
\texttt{matthew.badger@uconn.edu}}\par
\end{center}

\begin{reportabstract}
The side length of the smallest square that holds $n$ axis-parallel squares
of prescribed side lengths is the minimum of the costs of finitely many
packing strategies. Earlier papers gave complete lists of $3$ strategies for
seven squares and $23$ for eight, and proved that no shorter lists exist.
This report describes the corresponding results for nine, ten, and eleven
squares, where the least numbers of strategies are $150$, $1116$, and $8218$.
The formulas were found and proved by computer. We show some of the strategies
and explain how the lists were found, proved complete, and proved to be as short
as possible. We also explain why the sizes of circuits that compute these formulas
are tied to the question whether $\mathrm{NP}\subseteq\mathrm{P/poly}$. The complete
lists are in the online catalog that this report accompanies.
\end{reportabstract}

\begin{list}{}{\leftmargin=3em\rightmargin=3em}\item\relax\footnotesize
\textit{How to cite.} Matthew Badger, \emph{\reporttitle}, Technical Report No.~\reportnumber,
\cat{} version 0.2.0, Zenodo, 2026,
\href{https://doi.org/10.5281/zenodo.25615943}{doi:10.5281/zenodo.25615943}.\\[3pt]
\textit{License.} \copyright\ 2026 Matthew Badger. Licensed under the Creative Commons Attribution 4.0
International License, \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
\end{list}

\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:introduction}
Let $s=(s_0,s_1,\ldots,s_{n-1})$ be side lengths with
$s_0\ge s_1\ge\cdots\ge s_{n-1}\ge0$. Write $L_n^*(s)$ for the side length of
the smallest square that contains axis-parallel squares $Q_0,\ldots,Q_{n-1}$
of these side lengths with pairwise disjoint interiors. The squares may be
translated but not rotated. The papers~\cite{BadgerSeven,BadgerEight} give
exact formulas for $L_n^*$ when $n\le8$. For example,
\begin{equation}\label{eq:six}
L_6^*(s)=\max(s_0+s_1,\ s_2+s_3+s_4,\ s_1+s_4+s_5).
\end{equation}
For $n\ge7$ one maximum no longer suffices. For seven squares~\cite[Theorem~A]{BadgerSeven},
\begin{equation}\label{eq:seven}
\begin{aligned}
L_7^*(s)=\max\bigl(L_6^*(s),\min\{&\max(s_1+s_2+s_5,\ s_3+s_4+s_5+s_6),\\
&\max(s_0+s_5+s_6,\ s_1+s_3+s_6),\ s_1+s_4+s_5+s_6\}\bigr).
\end{aligned}
\end{equation}
Each of the three terms of the minimum, together with $L_6^*$, gives the cost of a packing
strategy. In general the formula is a minimum of costs, one for each strategy in a list, and
each cost is a maximum of sums of side lengths. Three strategies are needed for seven squares
and $23$ for eight.

This report describes the next three cases. The formulas themselves are too long
to print. They are listed in full, with a placement of the squares for every
strategy, in \cat~\cite{Catalog}, which writes $L_n$ for $L_n^*$. Version 0.2.0
of the catalog contains the results stated here.

\subsection{Results}
In a packing, a \emph{horizontal chain} is a set of squares whose projections to the
horizontal axis have pairwise disjoint interiors, and a \emph{vertical chain} is defined in
the same way with the vertical axis. The squares of a chain need not share any coordinates;
they only have to be pairwise separated along the same axis. The side sum of a chain, the sum
of the side lengths of its squares, is at most the side of the container. A \emph{strategy}
$\sigma$ for $n$ squares prescribes, for every pair of squares, at least one axis along which
the two are separated, and their order along that axis. A \emph{chain} of $\sigma$ is a set of
squares that $\sigma$ totally orders along one axis, so that the squares form a horizontal or a
vertical chain in every packing that follows $\sigma$. The \emph{cost} $\ell_\sigma(s)$ is the
largest side sum of a chain of $\sigma$, and the squares can be packed following $\sigma$ in a
square of side $L$ exactly when $L\ge\ell_\sigma(s)$~\cite[Lemma~2.4]{BadgerSeven}.
Section~\ref{sec:strategies} recalls the definitions in terms of partial orders. A list of
strategies is \emph{complete} if the minimum of its costs is $L_n^*(s)$ for every $s$.

\begin{theorem}[Formulas]\label{thm:formulas}
The lists of $150$, $1116$, and $8218$ strategies in~\cite{Catalog} are
complete for $n=9$, $10$, and $11$, respectively. Thus, for these $n$ and for every
$s_0\ge\cdots\ge s_{n-1}\ge0$,
\begin{equation}\label{eq:form}
L_n^*(s)=\max\Bigl(L_6^*(s),\ \min_{X}\max_{I\in X}\sum_{i\in I}s_i\Bigr),
\end{equation}
where $X$ runs over the collections of index sets listed in the catalog, one
collection for each strategy, and $L_6^*(s)$ uses the six largest squares.
\end{theorem}

For seven squares, the collections $\{\{1,2,5\},\{3,4,5,6\}\}$, $\{\{0,5,6\},\{1,3,6\}\}$,
and $\{\{1,4,5,6\}\}$ turn~\eqref{eq:form} into~\eqref{eq:seven}.

\begin{theorem}[Least numbers of strategies]\label{thm:least}
Every complete list of strategies has at least $150$ members for nine squares,
at least $1116$ for ten, and at least $8218$ for eleven.
\end{theorem}

Theorem~\ref{thm:least} concerns all strategies, including those that are not
in the catalog. Table~\ref{tab:counts} puts the three numbers next to those for fewer squares.

\begin{remark}\label{rem:convex}
The cost of a strategy is a maximum of linear functions and hence convex, so a complete list
of $m$ strategies writes $L_n^*$ as a minimum of $m$ convex functions. One can ask more
generally for the least $m$ such that $L_n^*=\min(h_1,\ldots,h_m)$ for some convex functions
$h_k$, which need not be costs of strategies. For seven and eight squares this least number is
again $3$ and $23$: the lower bounds of~\cite[Theorem~6.2]{BadgerSeven}
and~\cite[Theorem~1.1]{BadgerEight} hold for all convex functions.
At nine squares the two numbers begin to differ: $L_9^*$ is the minimum of $149$ convex
functions, and of no fewer, while $150$ strategies are needed. One convex function replaces
the costs of $\st{nine140}$ and $\st{nine149}$ (Section~\ref{sec:ex9}), and Z3 confirmed that its
minimum with the other $148$ costs is $L_9^*$. The convexity argument of
Section~\ref{sec:method} separates $149$ suitably chosen side vectors, so no fewer convex
functions suffice.
\end{remark}

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
number of squares $n$ & 6 & 7 & 8 & 9 & 10 & 11\\
\midrule
least number of strategies & 1 & 3 & 23 & 150 & 1116 & 8218\\
ratio to the previous number & & 3.00 & 7.67 & 6.52 & 7.44 & 7.36\\
\bottomrule
\end{tabular}
\medskip
\caption{The least numbers of strategies in a complete list. The results for $n\le8$ are
from~\cite{BadgerSeven,BadgerEight}.}
\label{tab:counts}
\end{table}

\subsection{Machine-verified proofs}
The papers on seven and eight squares contain written proofs. For eight squares we
established eight geometric lower bounds and showed how they imply that one of the $23$
strategies is optimal. For nine squares there are $150$ strategies, and the number of
occurrences of side sums beyond the three common sums of $L_6^*$ increases from $64$ to $609$.
A proof along the same lines might well fill a book. Much of the work would consist of
checking cases that differ very little from one another, and for ten and eleven squares the
lists are larger still. Nine squares is therefore a natural place to pass to proofs that
are verified by machine. We describe the geometric arguments and explain how the cases were
checked by computer.

The proof for eleven squares is a certificate that is checked in integer arithmetic,
without a solver. Setting $s_{10}=0$ in the formula for eleven squares gives the same
function as the formula for ten squares, and setting $s_9=s_{10}=0$ gives the formula for
nine squares. The solver Z3~\cite{Z3} confirms both identities in a few seconds
(Section~\ref{sec:padding}), so the certificate for eleven squares also proves that the
lists for nine and ten squares are complete. The direct proofs for nine and ten squares in
Section~\ref{sec:proofs}, and the statement in Remark~\ref{rem:convex} that $149$ convex
functions suffice for $L_9^*$, use Z3. For this report, new programs checked the
completeness of the list for nine squares and the statement about convex functions again with
Z3, against the data of version 0.2.0.

The catalog contains everything needed to check the formulas independently: the lists, the
orders and placements of the strategies, the witnesses, and the circuits. It does not contain
the intermediate bounds, separating side vectors, and certificates of the particular proofs
described here, or the programs that found and checked the formulas. Section~\ref{sec:proofs} concerns Theorem~\ref{thm:formulas}, and
Section~\ref{sec:least} concerns Theorem~\ref{thm:least}.

\section{Strategies and the catalog}\label{sec:strategies}
\subsection{Definitions}\label{sec:definitions}
We recall the definitions of~\cite{BadgerSeven}. They are closely related to
the sequence-pairs of Murata, Fujiyoshi, Nakatake, and
Kajitani~\cite{Murata96}.
\begin{definition}\label{def:strategy}
A \emph{strategy} for $n$ squares is a pair
$\sigma=(\prec_{\mathrm h},\prec_{\mathrm v})$ of strict partial orders on
$\{0,\ldots,n-1\}$ such that every two indices are comparable in at least one
of the orders. A \emph{chain} of $\sigma$ is a nonempty set of indices that is totally
ordered by $\prec_{\mathrm h}$ or by $\prec_{\mathrm v}$. The \emph{cost} of
$\sigma$ at $s$ is the largest \emph{side sum} $\sum_{i\in I}s_i$ of a chain $I$.
\end{definition}
Read $i\prec_{\mathrm h}j$ as ``$Q_i$ lies to the left of $Q_j$'' and
$i\prec_{\mathrm v}j$ as ``$Q_i$ lies below $Q_j$.'' The squares can be packed
with these relations in a square of side $L$ exactly when $L\ge\ell_\sigma(s)$,
and every packing arises from a strategy. Hence $L_n^*(s)$ is the minimum of
$\ell_\sigma(s)$ over all strategies~\cite[Proposition~2.5]{BadgerSeven}. The
number of strategies is finite but very large. The question is how few of them
are enough.

Because the sides are sorted, many chains never matter. If a chain $I$ can be
matched with part of a chain $J$ so that each index of $I$ is at least its partner
in $J$, then the side sum of $I$ is at most that of $J$ for every $s$. The three
sums in~\eqref{eq:six} are at most $L_n^*$ for every $n\ge6$, so they may be
added to every cost. The catalog lists only the sums that remain. For example, the first
strategy for nine squares, $\st{nine1}$, is listed as
\[
s_0+s_1+s_8,\qquad s_0+s_3+s_6,\qquad s_1+s_2+s_7,
\]
and its cost is the maximum of these three sums and $L_6^*(s)$. At its witness
$p=(45,43,40,36,34,33,29,27,23)$, drawn in Section~\ref{sec:examples}, the three sums are
$111$, $110$, and $110$, and $L_6^*(p)=110$. So the cost is $111$, and the bar under the
squares $Q_0$, $Q_1$, and $Q_8$ in the drawing shows where it comes from.

The orders of $\st{nine1}$ can be read off its drawing. Writing a chain as a string of
indices in its order, the maximal horizontal chains, from left to right, are
\[
05,\ 018,\ 074,\ 078,\ 618,\ 324,\ 325,\ 328,\ 624,\ 625,\ 628,\ 674,\ 678,
\]
and the maximal vertical chains, from bottom to top, are
\[
02,\ 05,\ 063,\ 172,\ 173,\ 175,\ 145,\ 845.
\]
The chains $018$, $063$, and $172$ give the three listed sums, and $324$ and $145$ give two
of the sums of $L_6^*$. Every other maximal chain can be matched index by index with one of
these five or with $01$, each index being at least its partner. For instance, $628$ is matched
with $018$ and $845$ with $145$. So no other chain can determine the cost.

\subsection{Names and families}
The strategies are called $\st{nine1}$ to $\st{nine150}$ for nine squares,
$\st{ten1}$ to $\st{ten1116}$ for ten squares, and $\st{eleven1}$ to $\st{eleven8218}$
for eleven squares. They are sorted by a
\emph{family code} $l$-$h$-$v$-$j$:
\begin{itemize}
\item $l$ is the largest number of squares in a chain;
\item $h$ is the largest number of squares other than $Q_0$ in a horizontal chain
that contains $Q_0$, and $v$ is the same number for vertical chains;
\item $j$ numbers the strategies that share $l$, $h$, and $v$.
\end{itemize}
For example, $\st{nine1}$ has the family code $3$-$2$-$2$-$1$: it has no chain of four
squares, $Q_0$ lies in the horizontal chain $018$ and in the vertical chain $063$, and it
is the first of the eight strategies in the family $3$-$2$-$2$. The largest family is
$4$-$2$-$2$ for each of the three lists, with $54$, $418$, and $2134$ strategies.
Reflections and the exchange of the axes do not change the cost of a strategy.
Among these variants the catalog uses one in which $Q_1$ lies to the right of $Q_0$ and
$Q_0$ is as far down as possible. The names are now permanent, because the lists are complete, they
have the least possible length, their strategies have this orientation, and they
are sorted by family. The names for ten and eleven squares differ from those in
version 0.1.0 of the catalog, because the lists there were not yet the shortest ones. For
eleven squares, version 0.1.0 listed $8224$ strategies. For ten squares, it numbered the $1117$
strategies found first and kept two of them, which one new strategy replaces, as retired
entries. The present names number the shortest lists in family order.

\subsection{Witnesses}
Each strategy comes with a \emph{witness}, an integer side vector at which it
is the only strategy in the list whose cost is $L_n^*$. Therefore, no strategy
can be deleted from a list. For example, at the witness $p$ of $\st{nine1}$ the least of
the other $149$ costs is $112$, while $\st{nine1}$ costs $111$. The witnesses have distinct
sides with greatest common divisor $1$. Among such vectors, a solver searched, within a time
limit, for one with the least $s_0$ and then the least sum of the sides; the witnesses are
therefore small, but they are not certified to be the smallest. This does not show that the
list is as short as possible, since several strategies might be replaced by fewer new ones.
Section~\ref{sec:least} returns to this point.

At most witnesses the smallest square matters: $L_n^*(s)$ exceeds the optimum
$L_{n-1}^*(s)$ for the $n-1$ largest squares. There are four strategies for ten squares and $43$ for eleven for which this is
impossible. Whenever such a strategy is the only one of least cost,
$L_n^*(s)=L_{n-1}^*(s)$, and the smallest square fits for free. At the witness of
$\st{ten18}$ in Section~\ref{sec:examples}, for instance, removing $Q_9$ leaves an optimal packing
of the other nine squares, of side $85$, and $Q_9$ fits back into a gap without moving
any of them.

\subsection{Some statistics}
Table~\ref{tab:stats} summarizes the lists. A few features deserve comment.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrr@{}}
\toprule
$n$ & 7 & 8 & 9 & 10 & 11\\
\midrule
strategies & 3 & 23 & 150 & 1\,116 & 8\,218\\
families $l$-$h$-$v$ & 2 & 7 & 13 & 26 & 43\\
listed sums, all strategies & 5 & 64 & 609 & 5\,753 & 50\,200\\
listed sums per strategy, average & 1.67 & 2.78 & 4.06 & 5.16 & 6.11\\
listed sums per strategy, largest & 2 & 4 & 6 & 8 & 10\\
distinct sums & 8 & 34 & 91 & 267 & 611\\
strategies not extending the list for $n-1$ & 1 & 13 & 69 & 526 & 3\,792\\
\bottomrule
\end{tabular}
\medskip
\caption{Statistics of the lists. The three sums in $L_6^*$ are included
among the distinct sums but not among the listed sums. The last row counts
the strategies whose cost, after the smallest square is removed, is not the cost of a
strategy in the list for $n-1$ squares.}
\label{tab:stats}
\end{table}

\emph{Few sums occur.} There are $2047$ nonempty subsets of eleven squares, but
only $611$ distinct sums appear in the formula for $L_{11}^*$.

\emph{Long chains.} For $n\ge10$ every strategy has a chain of four squares.
Indeed, label each square by the lengths of the longest horizontal and vertical
chains that end at it. Distinct squares get distinct labels, and without a
chain of four there would be only $3\times3=9$ labels. For nine squares, eight strategies have no chain of
four, and $\st{nine1}$ is one of them. At the other extreme, \cite[Theorem~B]{BadgerSeven} shows that $L_n^*(s)$
is always a sum of at most $n-3$ sides and that the sum
$s_1+s_4+s_5+\cdots+s_{n-1}$ is needed. In each of the three new lists exactly one strategy has a sum
with $n-3$ sides, and this is its only listed sum. It is the last strategy in the list:
$\st{nine150}$, $\st{ten1116}$, and $\st{eleven8218}$.

\emph{Deleting the smallest square.} Removing $Q_{n-1}$ from a strategy for $n$ squares leaves
a strategy for $n-1$ squares. One might expect its cost to be the cost of a strategy in the
previous list. We compare cost functions, not lists of sums, since two different lists can
define the same function. This already fails for one of the three strategies for seven squares, and for $13$ of
the $23$ strategies for eight squares. For nine, ten, and eleven squares, the cost of the
remaining strategy is not the cost of a strategy in the previous list in $69$, $526$, and $3792$ cases, respectively. Optimal arrangements of $n$
squares often do not extend optimal arrangements of the $n-1$ largest.

\section{Examples}\label{sec:examples}
Below are nine strategies each for nine, ten, and eleven squares. They are drawn as
in~\cite{BadgerSeven,BadgerEight}, with the placements of the catalog at its witnesses; the
vector below each name is the witness $s$. A teal bar below a packing records the horizontal
projections of a chain whose side sum is the side of the container. A purple bar on the
right records such a vertical chain. The listed sums are in Table~\ref{tab:sums}.
In the catalog's placements, the largest square $Q_0$ almost always sits in the lower left
corner, and at most three, four, and five squares touch no side of the container for nine,
ten, and eleven squares, respectively.

\clearpage
\vspace*{\fill}
\begin{center}{\scshape Nine squares}\end{center}
\vfill
\noindent\begin{minipage}[t]{0.325\textwidth}\centering
\par
\smallskip{\footnotesize $\st{eleven8218}$,\quad $L_{11}^*=208$\\ \scriptsize\thinmuskip=.8mu $(104,103,95,94,18,17,16,15,14,13,12)$}\par
\end{minipage}\par
\vfill
\clearpage

\subsection{Nine squares}\label{sec:ex9}
The strategy $\st{nine1}$ arranges nine squares of similar size in a distorted
$3\times3$ grid. The witness of $\st{nine41}$ is the one at which the squares
fill the largest part of the container, about $95.9\%$, among all witnesses for nine squares. For $\st{nine97}$ five
different sums are equal to the container side at the witness, the most for nine squares. In $\st{nine150}$ the four largest
squares form a $2\times2$ grid, and the other five stand in a column on top of $Q_1$.
The strategy $\st{nine4}$ is the only one for nine squares that places squares below $Q_0$:
$Q_7$ and $Q_8$ lie below it, and other squares lie above it and to its right, so $Q_0$ can
touch no side of the container except the left one. The strategy $\st{nine89}$ is one of five
with six listed sums, the largest number for nine squares. In the placement of $\st{nine74}$,
the three smallest squares touch no side of the container.

The strategies $\st{nine140}$ and $\st{nine149}$ explain why
$L_9^*$ needs $150$ strategies but only $149$ convex functions. No strategy can replace both,
but a single convex function can, a maximum of $17$ linear functions with
rational coefficients. It is not the cost of a strategy.

\subsection{Ten squares}\label{sec:ex10}
The strategy $\st{ten18}$ is one of the four for which $L_{10}^*=L_9^*$ whenever it is the only
strategy of least cost. At the witness shown, $Q_9$ has side $1$ and lies in a gap at the left edge of the container. The
strategy $\st{ten272}$ is the only one for ten squares in which $Q_1$ lies both to the right of $Q_0$ and
above it. The strategy $\st{ten758}$ allowed us to shorten the list: it never costs more than either
of two strategies in the list first found, which had $1117$ members. At the witness of $\st{ten362}$ the squares fill about
$96.8\%$ of the container, the most for ten squares. For $\st{ten879}$ five different sums are equal to the
container side. Six strategies for ten squares place squares below $Q_0$. In $\st{ten210}$
these are $Q_6$ and $Q_7$, and as for $\st{nine4}$, $Q_0$ can touch only the left side of the
container. The strategy $\st{ten997}$ is one of eight with eight listed sums, the largest number for
ten squares. In the placement of $\st{ten538}$, the four smallest squares touch no side of the
container.

\subsection{Eleven squares}
With eleven squares, $Q_0$ can be surrounded. In $\st{eleven2284}$ there are
squares to the left of $Q_0$, to its right, below it, and above it. The same
is true for $\st{eleven2285}$, $\st{eleven2287}$, and $\st{eleven2288}$, and for no other
strategy in the lists for seven to eleven squares. At the witness of $\st{eleven1731}$ the squares fill about $98.1\%$ of the
container, the most in the catalog. For $\st{eleven1084}$ eight different sums are equal to the
container side at the witness, the most in the catalog. Seven of them are listed sums; the
eighth is $s_2+s_3+s_4$ from $L_6^*$. This is why the drawing has eight bars while
Table~\ref{tab:sums} lists seven sums. In $208$ strategies for eleven squares
some squares lie below $Q_0$; in $\st{eleven1599}$ these are $Q_5$, $Q_9$, and $Q_{10}$. In the
placements of $\st{eleven7477}$ and $\st{eleven5862}$, the five smallest squares touch no side of the
container. The strategy $\st{eleven5862}$ is also one of the $43$ for which
$L_{11}^*=L_{10}^*$ whenever it is the only strategy of least cost; at its witness, $s_{10}=1$. The strategy $\st{eleven5623}$ is one of
eleven strategies with ten listed sums, the largest number that occurs. The strategy $\st{eleven7335}$ is one of the six
found in the last step, when the list was shortened from $8224$ to
$8218$ strategies.

\begingroup
\footnotesize
\renewcommand{\arraystretch}{1.12}
\begin{longtable}{@{}lll@{}}
\toprule
strategy & family & listed sums\\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\textsc{Table}~\ref{tab:sums} (continued)}\\
\toprule
strategy & family & listed sums\\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\noalign{\medskip}
\caption{The listed sums of the strategies in
Section~\ref{sec:examples}. A string of digits denotes a sum of side
lengths, and $\mathrm a$ stands for the index $10$. For instance, $049\mathrm a$ means
$s_0+s_4+s_9+s_{10}$. The cost of a strategy is the maximum of its listed sums and
$L_6^*=\max(01,234,145)$.}\label{tab:sums}
\endlastfoot
$\st{nine1}$ & 3-2-2-1 & $018,\ 036,\ 127$\\*
$\st{nine4}$ & 3-2-2-4 & $027,\ 056,\ 136$\\*
$\st{nine41}$ & 4-2-1-4 & $056,\ 136,\ 1457,\ 2378$\\*
$\st{nine74}$ & 4-2-2-25 & $038,\ 056,\ 1367$\\*
$\st{nine89}$ & 4-2-2-40 & $047,\ 056,\ 135,\ 1468,\ 2378,\ 2567$\\*
$\st{nine97}$ & 4-2-2-48 & $038,\ 046,\ 134,\ 1567,\ 2468$\\*
$\st{nine140}$ & 5-1-2-3 & $047,\ 135,\ 2456,\ 25678$\\*
$\st{nine149}$ & 5-2-2-2 & $047,\ 056,\ 135,\ 2378,\ 25678$\\*
$\st{nine150}$ & 6-1-1-1 & $145678$\\[4pt]
$\st{ten18}$ & 4-1-2-18 & $028,\ 056,\ 134,\ 2467$\\*
$\st{ten210}$ & 4-2-2-94 & $019,\ 026,\ 3789$\\*
$\st{ten272}$ & 4-2-2-156 & $029,\ 034,\ 127,\ 5689$\\*
$\st{ten362}$ & 4-2-2-246 & $038,\ 045,\ 136,\ 1379,\ 1458,\ 2567$\\*
$\st{ten538}$ & 4-2-3-4 & $056,\ 0378,\ 1369,\ 2567$\\*
$\st{ten758}$ & 5-1-2-9 & $059,\ 067,\ 124,\ 2369,\ 3456,\ 34578$\\*
$\st{ten879}$ & 5-2-1-36 & $048,\ 067,\ 134,\ 1456,\ 2367,\ 15789$\\*
$\st{ten997}$ & 5-2-2-112 & $047,\ 056,\ 126,\ 135,\ 1369,\ 2378,\ 2459,\ 25789$\\*
$\st{ten1116}$ & 7-1-1-1 & $1456789$\\[4pt]
$\st{eleven1084}$ & 4-2-2-930 & $029,\ 047,\ 056,\ 127,\ 135,\ 1458,\ 2378$\\*
$\st{eleven1599}$ & 4-2-2-1445 & $018,\ 027,\ 035,\ 126,\ 159\mathrm a,\ 4789$\\*
$\st{eleven1731}$ & 4-2-2-1577 & $01\mathrm a,\ 038,\ 047,\ 056,\ 125,\ 1789,\ 467\mathrm a$\\*
$\st{eleven2284}$ & 4-2-2-2130 & $019,\ 035,\ 126,\ 489\mathrm a,\ 5678$\\*
$\st{eleven5623}$ & 5-2-2-1010 & $029,\ 047,\ 056,\ 126,\ 135,\ 136\mathrm a,\ 2378,\ 245\mathrm a,$\\*
 & & $4569,\ 2578\mathrm a$\\*
$\st{eleven5862}$ & 5-2-2-1249 & $039,\ 056,\ 13678$\\*
$\st{eleven7335}$ & 5-3-2-587 & $046,\ 134,\ 049\mathrm a,\ 1369,\ 2378,\ 2467,\ 1568\mathrm a,\ 24789$\\*
$\st{eleven7477}$ & 5-3-3-129 & $135,\ 0489,\ 0567,\ 147\mathrm a,\ 239\mathrm a,\ 25678$\\*
$\st{eleven8218}$ & 8-1-1-1 & $1456789\mathrm a$\\
\end{longtable}
\endgroup

\section{How the formulas were found}\label{sec:search}
\subsection{Nine squares}
The search for a nine-square formula took place in October 2026. As for eight squares, it
compared a growing list of strategies with exact optima at integer side
vectors, and added a strategy when it failed. A first candidate with $157$ costs, dated
October 22, turned out to be incomplete. After corrections, a search that started from a single strategy
produced a list of $150$ strategies on October 24. No side vector contradicted it, but
such tests cannot prove completeness. The proof came on November 26.

\subsection{Counterexample-guided search}
Lists of integer side vectors become expensive as $n$ grows. The first search for ten
squares worked through them on November 27--29 and found a list of $1117$ strategies.
For eleven squares we let the solver choose the side vectors. The method keeps
two growing collections:
\begin{itemize}
\item \emph{strategies}, each of which gives an upper bound for $L_n^*$ at every $s$;
\item \emph{cuts}, which are lower bounds of the form
\begin{equation}\label{eq:cut}
L_n^*(s)\ge\min_{I\in\mathcal B}\sum_{i\in I}s_i\quad\text{for every }s,
\end{equation}
where $\mathcal B$ is a collection of index sets.
\end{itemize}
Let $F$ be the minimum of the costs found so far, and let $B$ be the largest known lower bound,
which also uses the formula for $n-1$ squares. Then $B\le L_n^*\le F$. The method repeats the steps in
Figure~\ref{fig:loop}. If Z3 finds a side vector with $B(s)<F(s)$, a
second query asks whether the squares fit into a container of side less than
$F(s)$. If they do, an optimal packing at $s$ gives a new strategy. If they do not, the reason
for the failure involves only which sums are too large, and it gives a cut that
is valid for every side vector. When no $s$ with $B(s)<F(s)$ remains, the list is
complete.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[box/.style={draw,rounded corners=2pt,align=center,font=\footnotesize,inner sep=5pt},
lab/.style={font=\footnotesize,align=center},>={Stealth[length=5pt]}]
\node[box,text width=4.1cm] (m) at (0,0) {Is there an $s$ with\\ $B(s)<F(s)$?};
\node[box,text width=4.4cm] (o) at (7.4,0) {Do the squares fit in a container of side less than $F(s)$?};
\node[box,text width=3.6cm] (c) at (4.3,2.5) {new cut: $B$ increases};
\node[box,text width=3.6cm] (n) at (4.3,-2.5) {new strategy: $F$ decreases};
\node[box,text width=2.2cm] (d) at (-4.7,0) {$F=L_n^*$};
\draw[->] (m) -- node[lab,above] {yes: $s$} (o);
\draw[->] (m) -- node[lab,above] {no} (d);
\draw[->] (o.north) |- node[lab,pos=.25,right] {no} (c.east);
\draw[->] (o.south) |- node[lab,pos=.25,right] {yes} (n.east);
\draw[->] (c.west) -| (m.north);
\draw[->] (n.west) -| (m.south);
\end{tikzpicture}
\caption{The search. $F$ is the minimum of the costs of the strategies found so far, and
$B$ is the largest of the lower bounds found so far.}
\label{fig:loop}
\end{figure}

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrrrrl@{}}
\toprule
$n$ & start & rounds & packing queries & strategies & cuts & time\\
\midrule
7 & 3 & 2 & 6 & 3 & 3 & 1 second\\
8 & 13 & 5 & 208 & 23 & 44 & 6 seconds\\
9 & 81 & 49 & 1\,464 & 150 & 518 & 84 seconds\\
10 & 297 & 1\,073 & 29\,425 & 1\,117 & 10\,439 & 70 minutes\\
11 & 856 & 33\,538 & 746\,413 & 8\,224 & 303\,122 & 6 days 9 hours\\
\bottomrule
\end{tabular}
\medskip
\caption{The search on one laptop computer, with an AMD Ryzen~9 9955HX processor (16 cores, 32 threads) and 32~GB of memory. Each run starts with strategies obtained by inserting one more
square into the strategies for $n-1$ squares (column ``start''). A round treats up to
$24$ side vectors. The time for $n=11$ is calendar time and includes interruptions.}
\label{tab:runs}
\end{table}

Table~\ref{tab:runs} records the runs. For $n\le10$ they were tests, since the formulas
were already known, and each run ended with a list that defines the same function.
The run for eleven squares lasted from December 8 to December 15. It gave no sign of
how close it was to the end: for ten squares, new strategies had
appeared until the second-to-last round. A later version of the program repeats the search for ten squares
in under three minutes.

\section{How completeness was proved}\label{sec:proofs}
A completed search is strong evidence, but it relies on the correctness of
several hundred thousand answers of a solver. The proofs were made separately.

Let $F_n$ denote the published formula, the right side of~\eqref{eq:form}. Theorem~\ref{thm:formulas}
states that $F_n=L_n^*$. The two inequalities are proved separately.

\subsection{Upper bounds}
For every strategy in the catalog, a program checks that the two relations are partial
orders and that every two squares are comparable in at least one of them. To identify the
printed cost with the cost of the strategy, it checks that each listed sum comes from a chain
and that every other chain has a side sum at most the printed cost, for every sorted $s$. For
the latter it asks whether the sum of the chain can exceed one while all the sums that define
the printed cost are at most one. Matching the chain against a single sum, as in
Section~\ref{sec:strategies}, need not suffice. For example, writing $s_{137}=s_1+s_3+s_7$
and likewise for other subscripts,
\[
2s_{137}\le s_{01}+s_{2356},
\]
because $s_1\le s_0$, $s_3\le s_2$, and $2s_7\le s_5+s_6$. So $s_{137}$ is at most the larger
of $s_{01}$ and $s_{2356}$, although it is not bounded by either one alone. The catalog also gives
the coordinates of the squares in terms of $s$ and the container side $L$. They were checked to give a
packing for every $s$ and every $L$ at least the cost. Hence $L_n^*\le F_n$.

\subsection{Nine squares}\label{sec:query}
By homogeneity we may take a container of side one. If $F_9\le L_9^*$ failed, there would be nine
squares that fit into the unit square although every strategy in the list costs more than
one. This statement is a formula in real variables (the sides) and Boolean
variables (the two orders), and a reader can set it up from the catalog alone. Write
$s(I)=\sum_{i\in I}s_i$. All of the following assertions go into one solver.
\begin{quote}\small
Declare real sides $s_0,\ldots,s_{n-1}$ and Boolean variables $H_{ij}$, $V_{ij}$ for distinct $i,j$.\\
Assert $s_0\ge\cdots\ge s_{n-1}>0$ and $s(\{0,1\})\le1$, $s(\{2,3,4\})\le1$, $s(\{1,4,5\})\le1$.\\
For every catalog entry $X$: assert $\bigvee_{I\in X}\bigl(s(I)>1\bigr)$.\\
For every $i<j$: assert $H_{ij}\vee H_{ji}\vee V_{ij}\vee V_{ji}$. Assert $H_{01}$.\\
For each $A\in\{H,V\}$:\\
\hspace*{1.5em}for every $i<j$, assert $\neg(A_{ij}\wedge A_{ji})$;\\
\hspace*{1.5em}for distinct $i,j,k$, assert $(A_{ij}\wedge A_{jk})\Rightarrow A_{ik}$;\\
\hspace*{1.5em}for every $I$ with $|I|\ge3$, assert $s(I)>1\Rightarrow\bigvee_{i<j\text{ in }I}(\neg A_{ij}\wedge\neg A_{ji})$.\\
Check satisfiability.
\end{quote}
The key is the last implication: a set whose sides sum to more than one cannot be a chain
in either order. The incomparable pair may differ between the two orders, and the bound
$s_0+s_1\le1$ handles all sets of two squares. Exchanging the axes and reflecting justify
$H_{01}$. A satisfying assignment would give a counterexample. For nine squares Z3 answers
\emph{unsatisfiable} in a few seconds, which proves $F_9\le L_9^*$; continuity covers zero
sides. If any one strategy is removed from the list, the answer becomes \emph{satisfiable}.

\subsection{Ten squares}
The same query for ten squares did not finish within a minute, and we divided the problem into a geometric part and an arithmetic
part. The geometric part proves $2931$ cuts of the form~\eqref{eq:cut}. Such a cut
is a finite combinatorial statement: every strategy has a chain whose side sum is at least one of the sums in
$\mathcal B$ for every $s$. A typical example is
\[
L_{10}^*(s)\ge\min(s_1+s_3+s_9,\ s_2+s_3+s_8+s_9,\ s_1+s_4+s_5+s_6+s_7+s_8+s_9).
\]
To see how it begins, suppose that all three sums are too large for the container. Then no
three of the four largest squares form a chain, so these squares form a distorted $2\times2$
grid. The computation shows that the other six squares cannot be added.

The arithmetic part shows that the cuts imply the formula. It also uses the bound
$L_{10}^*(s)\ge s_6+s_7+s_8+s_9$, which holds because there is always a chain of
four, and the bound $L_{10}^*(s)\ge L_9^*(s_0,\ldots,s_8)$. The question is now whether real numbers
$s_0\ge\cdots\ge s_9\ge0$ can satisfy all these bounds for $L=1$ although every strategy
costs more than one. Z3 showed in about five seconds that they cannot. The
same conclusion has a certificate that a short program can check without a solver.

This proof was given for the list of $1117$ strategies found first, and the
list of $1116$ in the catalog has the same minimum. A short calculation shows this. Two
strategies of the longer list were replaced by $\st{ten758}$ (Section~\ref{sec:ex10}). All
three share the sums $067$, $3456$, and $34578$ and the sums of $L_6^*$, in the notation
of Table~\ref{tab:sums}. Their other sums are
\[
049,\ 124,\ 2369\qquad\text{and}\qquad 059,\ 123\qquad\text{and, for }\st{ten758},\qquad 059,\ 124,\ 2369.
\]
Since $s_{059}\le s_{049}$, the strategy $\st{ten758}$ never costs more than the first.
It never costs more than the second either, because $s_{124}\le s_{123}$ and
$2s_{2369}\le s_{123}+s_{34578}$; the latter follows by adding $s_2\le s_1$, $2s_6\le s_4+s_5$,
and $2s_9\le s_7+s_8$. As $\st{ten758}$ is itself a strategy, with a placement in the
catalog, the minimum does not change.

\subsection{Eleven squares}\label{sec:eleven}
The proof for eleven squares has the same two parts, and neither uses a
solver or the formula for ten squares. The geometric part rests on an
observation that uses that the items are squares and not rectangles. Order the centers
$(x_i,y_i)$ once by $x_i+y_i$ and once by $x_i-y_i$. If two squares are in the same order both times,
their centers are at least as far apart horizontally as vertically, and hence the
squares are separated horizontally. If the orders disagree, the squares are separated
vertically. Every packing therefore determines two permutations of the squares, and
every set of indices on which the permutations agree throughout, or disagree
throughout, is a chain. To prove a cut, the program inserts the squares one at a time into both
permutations and stops when a forbidden chain appears. It did this for $86{,}644$ bounds
in about $1.55$ billion steps.

The arithmetic part considers for each relevant sum $\sum_{i\in I}s_i$ only
whether it exceeds one. Some combinations are impossible. For example,
\begin{equation}\label{eq:exchange}
(s_0+s_4+s_9+s_{10})+(s_1+s_5+s_6+s_7)\le(s_0+s_4+s_6)+(s_1+s_5+s_6+s_8+s_{10}),
\end{equation}
because $s_7+s_9\le s_6+s_8$. Hence the two sums on the left cannot both exceed one if
neither sum on the right does. The certificate consists of $17{,}054$ relations of this kind and
$132{,}375$ elementary logical deductions that end in a contradiction. It is checked
with integer arithmetic. Each deduction proposes a new clause, a disjunction of statements of
the form ``this sum exceeds one'' or its negation, and cites some earlier clauses. To check
it, assume that the proposed clause is false. Read the cited clauses in order. Each of
them, given the truth values fixed so far, forces one more truth value, until the last
cited clause is contradicted. The proposed clause is then a consequence of the earlier
ones. The certificate ends with the empty clause, which says that no assignment of truth
values is consistent with a packing in the unit square in which every strategy costs more
than one.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rlll@{}}
\toprule
$n$ & geometric part & arithmetic part & date\\
\midrule
9 & \multicolumn{2}{l}{one query, about 9 seconds} & November 26\\
10 & $2931$ cuts & one query, or a certificate & December 8\\
11 & $86{,}644$ bounds & certificate, no solver & December 24 and 28\\
\bottomrule
\end{tabular}
\medskip
\caption{The proofs of Theorem~\ref{thm:formulas}. For ten squares the proof was given for the
list of $1117$ strategies; the list of $1116$ has the same minimum. For eleven squares, the proof of December 24 was for the list of $8224$ strategies
and that of December 28 for the list of $8218$.}
\label{tab:proofs}
\end{table}

\subsection{Nine and ten squares from eleven}\label{sec:padding}
Once $F_{11}=L_{11}^*$ is established, the smaller formulas can be checked against it.
Adding squares of side zero does not change the optimum, so
$L_n^*(s)=L_{11}^*(s,0,\ldots,0)$ for $n=9,10$. It is therefore enough to show that
$F_n(s)=F_{11}(s,0,\ldots,0)$. By homogeneity this means that no $s_0\ge\cdots\ge s_{n-1}\ge0$
satisfies exactly one of $F_n(s)\le1$ and $F_{11}(s,0,\ldots,0)\le1$. For each of the two
directions this is a single query with linear constraints and disjunctions, and Z3 answers
\emph{unsatisfiable} in at most a few seconds for both $n=9$ and $n=10$. This check is
independent of the direct proofs for nine and ten squares.

\section{Why the lists cannot be shortened}\label{sec:least}
\subsection{The method}\label{sec:method}
Suppose that $N$ side vectors $p_1,\ldots,p_N$ have the property that no strategy is optimal at two of
them. A complete list contains, for each $k$, a strategy that is optimal at $p_k$. These
strategies are different, and so the list has at least $N$ members. To prove
Theorem~\ref{thm:least} it is enough to find as many such side vectors as there are strategies in the
list. The witnesses are the natural first choice.

There are two ways to show that no strategy is optimal at both $p$ and $q$.

\emph{Convexity.} The cost of a strategy is a convex function. If it equals
$L_n^*$ at $p$ and at $q$, then $L_n^*$ is at most the linear interpolation of its two values
on the segment from $p$ to $q$. If $L_n^*$ is larger than that at some point of
the segment, no convex function that is at least $L_n^*$ can agree with it at both ends. This is the
argument used in~\cite{BadgerSeven,BadgerEight}. It is cheap to
check, and it applies to all convex functions.

For example, let $p$ be the witness of $\st{nine1}$ and $q=(31,29,26,25,23,22,19,18,17)$ the
witness of $\st{nine4}$, drawn next to it in Section~\ref{sec:examples}. Then $L_9^*(p)=111$ and
$L_9^*(q)=75$, so the chord has height $93$ at the midpoint, while
$L_9^*\bigl((p+q)/2\bigr)=187/2$. No strategy is optimal at both $p$ and $q$. A faster test
usually decides at once. Near $p$, $L_9^*$ equals the cost of $\st{nine1}$, the only strategy of
least cost at $p$, and this cost is at least $s_0+s_1+s_8$. This linear function equals the
chord at $p$ and is $77>75$ at $q$, so it lies above the chord on the rest of the segment.
Hence $L_9^*$ exceeds the chord just after leaving $p$.

\emph{Exhaustive search.} If convexity does not decide, one can search for a common strategy. The
search may be restricted to strategies in which every two squares are comparable in exactly
one of the two orders. Because the reduction must hold at $p$ and $q$ simultaneously, it is
stated for the orders themselves.

\begin{lemma}\label{lem:reduce}
For every strategy $\sigma=(\prec_{\mathrm h},\prec_{\mathrm v})$ there is a strategy
$\tau=(\prec_{\mathrm h}',\prec_{\mathrm v}')$ with ${\prec_{\mathrm h}'}\subseteq{\prec_{\mathrm h}}$
and ${\prec_{\mathrm v}'}\subseteq{\prec_{\mathrm v}}$ in which every two indices are comparable in
exactly one order. In particular, $\ell_\tau(s)\le\ell_\sigma(s)$ for every $s$.
\end{lemma}

\begin{proof}
Call a pair \emph{double} if it is comparable in both orders. If a double pair $\{a,b\}$ is a
cover in one of the orders, that is, no index lies strictly between $a$ and $b$ in it, then
deleting the pair from that order leaves a strict partial order, $a$ and $b$ stay comparable in
the other order, and no new chains appear. It is therefore enough to show that if there are
double pairs, one of them is a cover in some order. Suppose not. Choose a double pair with
$a\prec_{\mathrm h}b$ and as few indices as possible strictly between $a$ and $b$ in
$\prec_{\mathrm h}$, and reverse $\prec_{\mathrm v}$ if necessary so that $a\prec_{\mathrm v}b$.
Some $c$ satisfies $a\prec_{\mathrm h}c\prec_{\mathrm h}b$, and by the choice of the pair, $c$ is
incomparable with $a$ and with $b$ in $\prec_{\mathrm v}$. Let $d$ be minimal in
$\prec_{\mathrm v}$ among the indices strictly between $a$ and $b$ in $\prec_{\mathrm v}$. If $c$
and $d$ were comparable in $\prec_{\mathrm v}$, then $c$ would be comparable with $a$ or $b$ there,
so $c$ and $d$ are comparable in $\prec_{\mathrm h}$. If $c\prec_{\mathrm h}d$, then
$a\prec_{\mathrm h}d$, and $\{a,d\}$ is a double pair that is a cover in $\prec_{\mathrm v}$, which
is impossible. Hence $d\prec_{\mathrm h}c\prec_{\mathrm h}b$, so $\{d,b\}$ is a double pair with
$d\prec_{\mathrm v}b$, $c$ again lies between $d$ and $b$ in $\prec_{\mathrm h}$ and is
incomparable with both in $\prec_{\mathrm v}$, and fewer indices lie between $d$ and $b$ than
between $a$ and $b$ in $\prec_{\mathrm v}$. Repeating this with $d$ in place of $a$ gives
an infinite descent, a contradiction.
\end{proof}

In a strategy of this kind, ${\prec_{\mathrm h}}\cup{\prec_{\mathrm v}}$ and
${\prec_{\mathrm h}}\cup{\succ_{\mathrm v}}$ are total orders, so the strategy is the same as a
pair of permutations, a sequence-pair in the sense of~\cite{Murata96}. If some strategy is
optimal at both $p$ and $q$, then by Lemma~\ref{lem:reduce} so is a pair of permutations. The
search inserts the squares one at a time into both permutations, as in
Section~\ref{sec:eleven}, and stops as soon as some chain is too long at $p$ or at $q$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}rrrl@{}}
\toprule
$n$ & side vectors & pairs & how the pairs were separated\\
\midrule
9 & 150 & 11\,175 & search, $4.6\times10^{8}$ partial strategies\\
10 & 1\,116 & 622\,170 & search, $6.0\times10^{10}$ partial strategies\\
11 & 8\,218 & 33\,763\,653 & convexity for all but $101$ pairs\\
\bottomrule
\end{tabular}
\medskip
\caption{The proofs of Theorem~\ref{thm:least}. They are dated December 27 for nine and ten squares and
December 28 for eleven. For eleven squares, the last $101$ pairs were settled by logical certificates.}
\label{tab:least}
\end{table}

\subsection{Nine and ten squares}
For nine squares, $149$ of the $150$ side vectors are witnesses from the catalog.
The exception is $\st{nine139}$, whose witness shares an optimal
strategy, not in the catalog, with the witness of $\st{nine115}$. For ten squares, $1110$ of the vectors are witnesses.
Exactly eight pairs of witnesses share an optimal strategy, and moving six
of the vectors removes all eight coincidences.

\subsection{Eleven squares: from 8224 to 8218}\label{sec:shorten}
The search ended with $8224$ strategies, and each of them had a witness. Nevertheless,
the list was too long: six new strategies replace twelve old ones. The following
case shows how this is possible. One of the twelve strategies had the listed sums
\[
046,\ 134,\ 058\mathrm a,\ 1369,\ 2378,\ 2467,\ 1568\mathrm a,\ 24789
\]
in the notation of Table~\ref{tab:sums}. Suppose that all of them are at most $L$. Every sum
of the new strategy $\st{eleven7335}$ is then at most $L$, except possibly $049\mathrm a$. Every
sum of $\st{eleven6277}$ is at most $L$, except possibly $1567$. By~\eqref{eq:exchange}, the
sums $049\mathrm a$ and $1567$ are not both larger than $L$. Thus, one of these
two strategies always costs no more than the old one. The twelve replacements together require $58$ such
cases.

A list can be too long although no member can be deleted. This was no
accident: a second search for eleven squares ended with $8225$
strategies, again none superfluous.

\subsection{Eleven squares: why 8217 strategies do not suffice}
For eleven squares the lower bound uses a separate collection of $8218$ side vectors rather
than the witnesses. It gives $33{,}763{,}653$ pairs. The endpoint test above separates
$33{,}763{,}299$ of them. For each remaining pair and each strategy of the list, the set of
points of the segment where the cost of the strategy is at most the chord is a closed
interval, possibly empty, obtained by intersecting one inequality for each listed sum.
If these intervals do not cover the segment, then $L_{11}^*$ exceeds the chord somewhere, and
this separates another $253$ pairs. For each of the last $101$ pairs we asked whether the
same two orders could work at both endpoints, forbidding as a chain every set whose side sum
exceeds the optimum at either endpoint. The orders are general strict partial orders,
encoded by Boolean variables. In each case the constraints lead to a contradiction,
recorded as a certificate of $141{,}012$ deductions of the kind described in
Section~\ref{sec:eleven}. Hence no strategy, in the catalog or not, is optimal at two of the
$8218$ side vectors, and every complete list has at least $8218$ members.

\section{Circuits and complexity}\label{sec:circuits}

\subsection{Small circuits}

Evaluating~\eqref{eq:form} one strategy at a time takes many
operations. A sum of sides that occurs in several strategies need
only be computed once. How few operations suffice if we can reuse
any intermediate result?

A \emph{signed PL circuit} starts with the side lengths
$s_0\ge\cdots\ge s_{n-1}\ge0$. Each gate computes the sum,
difference, maximum, or minimum of two previously available numbers.
We count each gate once, however often its output is used.
There are no constants, so every gate computes a positively homogeneous
function of the inputs. The word \emph{signed} refers to subtraction,
which the unsigned model UPL of the catalog does not allow. A
\emph{DC circuit} computes $L_n^*=A-B$, where $A$ and $B$ use only
addition and maximum. Thus, it expresses $L_n^*$ as a difference of
two convex functions. We count the final subtraction.

Let $r(n)$ be the least number of gates in a signed PL circuit for
$L_n^*$ on the ordered cone. A complete list of $m(n)$ strategies
gives the bound $r(n)=O(m(n)\,n^2)$ even without subtraction. For
each strategy we compute longest paths in the two orders using
$O(n^2)$ additions and maxima, then take the minimum of the costs.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$n$ & 6 & 7 & 8 & 9 & 10 & 11\\
\midrule
Signed PL & $\mathbf{6}$ & $\mathbf{16}$ & 61 & 258 & 1596 & 9259\\
DC & & $\mathbf{21}$ & 106 & 675 & 4149 & 26691\\
\bottomrule
\end{tabular}
\medskip
\caption{Numbers of gates in the smallest known circuits for $L_n^*$.
The entries in bold are the least possible in the indicated model.}
\label{tab:circuits}
\end{table}

Table~\ref{tab:circuits} gives the sizes of the shortest programs in
the catalog. For eight through eleven squares, version 0.1.0 gave
signed PL circuits with $63$, $267$, $1779$, and $10848$ gates,
respectively. Version 0.2.0 reduces these counts to $61$, $258$,
$1596$, and $9259$.
Section~\ref{sec:finding} describes how we found the new circuits.

We verified that each circuit in Table~\ref{tab:circuits} computes
the corresponding formula $F_n$ on the entire ordered cone. For a
circuit with output $C$, it suffices to ask whether exactly one of
$C(s)\ge1$ and $F_n(s)\ge1$ can hold. Indeed, if the two values
differ, the larger is positive since $F_n(s)>0$ for $s\ne0$.
Scaling $s$ makes the larger value equal to $1$. Each gate can be
described by linear constraints and disjunctions. For $n\le9$ we
can ask Z3 this question directly. For ten and eleven squares we
first pushed the additions and subtractions through the comparisons
to obtain an expression in minima and maxima of linear forms. We
then split the test into smaller ones using strategies and cuts,
as illustrated for nine squares in Section~\ref{sec:finding}.

Verification gives upper bounds. To prove $r(6)=6$ we also ruled out
all circuits with at most five gates by exhaustive search. The lower
bounds for seven squares, giving $r(7)=16$ and a minimum of $21$ gates
for DC circuits, will appear in a later technical report in this
series. Both minima are open for $n\ge8$.

\subsection{Why the sizes of circuits matter}\label{sec:complexity}

When $n$ is part of the input, deciding whether $n$ squares with
integer sides fit in a square of side $L$ is strongly
NP-complete~\cite{Leung90}. In particular, it remains
NP-complete when the side lengths are bounded by a fixed polynomial
in $n$. We first explain what this means for circuits on a
finite set of inputs.

A \emph{non-homogeneous signed PL circuit} may use the constant $1$
in addition to the inputs. Let $c(n)$ be the least number of gates
in such a circuit that computes $L_n^*$ on
$\{0,1,\ldots,n\}^n$. Here the inputs need not be ordered.

\begin{proposition}\label{prop:complexity}
The following are equivalent.
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\mathrm{NP}\not\subseteq\mathrm{P/poly}$, that is, some problem
in $\mathrm{NP}$ has no family of polynomial-size Boolean circuits.
\item For every polynomial $p$ there are infinitely many $n$ with
$c(n)>p(n)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Suppose first that $c(n)$ is bounded by a polynomial. If the sides
in the strongly NP-complete problem are bounded by $q(n)$, append
zeros to obtain $N=\max\{n,\lceil q(n)\rceil\}$ squares. The optimum
is unchanged and the new input lies in $\{0,1,\ldots,N\}^N$. Each
gate increases the maximum bit length of the available integers by
at most one. Thus, Boolean circuits of polynomial size can simulate
the circuit for $N$ squares and compare its output with $L$. It follows
that $\mathrm{NP}\subseteq\mathrm{P/poly}$.

Conversely, suppose that $\mathrm{NP}\subseteq\mathrm{P/poly}$.
By~\eqref{eq:form}, the optimum for integer sides is an integer
between $0$ and $\sum_i s_i$. Binary search using the decision problem
therefore gives Boolean circuits of polynomial size for its value.
To simulate them, we first read the bits of each input from most to
least significant. For an integer remainder $x$, the bit testing $x\ge2^k$
is $b=\min(1,\max(0,x-2^k+1))$. Replace $x$ by $x-2^k b$ and continue.
We obtain $0$ as $1-1$ and multiply by powers of two by repeated
doubling. On bits, $\min$, $\max$, and $1-x$ implement AND, OR, and
NOT. Doubling and adding the output bits recovers the value. Thus,
$c(n)$ is bounded by a polynomial.
\end{proof}

For square packing we can dispense with the constant $1$ and require
the circuit to work for arbitrary real side lengths.

\begin{theorem}\label{thm:complexity}
$\mathrm{NP}\not\subseteq\mathrm{P/poly}$ if and only if for every
polynomial $p$ there are infinitely many $n$ with $r(n)>p(n)$.
\end{theorem}

\begin{proof}
Sorting takes $O(n^2)$ minima and maxima, so $c(n)\le r(n)+O(n^2)$.
Thus, if $r(n)$ is bounded by a polynomial, then
$\mathrm{NP}\subseteq\mathrm{P/poly}$ by Proposition~\ref{prop:complexity}.

For the converse, suppose that $\mathrm{NP}\subseteq\mathrm{P/poly}$.
Extend $L_n^*$ to $\mathbb R^n$ by replacing each negative coordinate
by zero and sorting the resulting list. This gives a continuous,
positively homogeneous piecewise linear function. By~\eqref{eq:form},
each linear piece is a sum of distinct coordinates, so its coefficients
belong to $\{0,1\}$. The binary search in the proof of
Proposition~\ref{prop:complexity} works for integer inputs of any bit
length, with Boolean circuit size polynomial in the input length.

The passage from integer inputs to real inputs is the content of a
theorem of Black, Hertrich, Kober, Loho, and
Stargalla~\cite[Corollary~1.4]{BHKLS26}. For positively homogeneous
continuous piecewise linear functions with integer coefficients of
polynomial size, such Boolean circuits yield polynomial-size circuits
on all of $\mathbb R^n$ with gates $+$, $-$, and $\max$ and only the
constant $0$. We can compute $0=s_0-s_0$ once. Restricting to the
ordered cone gives the required polynomial bound for $r(n)$.
\end{proof}

By Theorem~\ref{thm:complexity}, a proof that no polynomial bounds
$r(n)$ would separate $\mathrm{P}$ from $\mathrm{NP}$, since
$\mathrm{P}\subseteq\mathrm{P/poly}$. A polynomial upper bound would
imply $\mathrm{NP}\subseteq\mathrm{P/poly}$ and thus collapse the
polynomial hierarchy to its second level by the
Karp--Lipton theorem~\cite{KarpLipton82}. The exact values $r(6)=6$
and $r(7)=16$ give us the first data on the growth of $r(n)$. We
know of no comparable exact gate counts for other NP-hard optimization
problems in this model.

\subsection{How we found the signed PL circuits}\label{sec:finding}

Starting with our earlier circuits for eight through eleven squares,
we looked for gates whose outputs we could replace by numbers already
available elsewhere in the circuit. The two numbers need not agree.
For example, in $\max(w,\min(u,v))$ we can replace $\min(u,v)$ by $u$
if $w\ge u$ whenever $v<u$. In a large circuit the effect of a change
may disappear only after many more operations. We first tried each
replacement on integer inputs and kept counterexamples for later tests.

It helped to allow changes that saved no gates. In a $260$-gate circuit
for nine squares we changed one argument of a minimum, leaving the size
at $260$. We could then replace $\max(x,\max(y,\min(z,w)))$ by
$\max(x,z)$. The two inner gates had no other uses, so the size fell
to $258$. Each step preserved the answer on the entire ordered cone.
The order matters. At $(43,40,31,27,17,14,14,13,13)$ the second change
alone gives $84$ in place of $83$. For eleven squares a round of $712$
changes left the size at $9340$. The next $32$ changes saved $14$ gates.

How do we check that a change preserves the answer? Consider the $150$
strategies for nine squares. Write the side sums for each strategy in
a row and let $R_i$ be the maximum in row $i$. To detect an overestimate
by a circuit $C$ we can test whether $C>R_i$ one row at a time. To
detect an underestimate we would have to ask whether $C<R_i$ for
\emph{every} row simultaneously. The cuts of Section~\ref{sec:search}
let us split this test as well.

Choose one sum from each row. The minimum of the chosen sums is a
lower bound for $L_9^*$. Taking the maximum over all choices recovers
$L_9^*$, since at any input we can choose a largest sum in each row.
To see how to reduce the number of choices, mark the sums that are at
least $t$ at an input $s$. Whenever every row has a mark, we need
one choice consisting entirely of marked sums. It suffices to cover
the inclusion-minimal sets of marks that arise in this way as $s$
and $t$ vary. One choice can cover several such sets.

We found that $144$ choices suffice. Write the chosen sums as the
columns of a $150\times144$ matrix $M$. Each column gives a cut
$D_j=\min_i M_{ij}$. We have
\[
  \min_i R_i(s)=L_9^*(s)=\max_j D_j(s).
\]
Indeed, $D_j\le M_{ij}\le R_i$ for every $i,j$. For the reverse
inequality Z3 ruled out $\min_i R_i\ge1>\max_j D_j$, which suffices
by homogeneity.

The matrix $M$ has a saddle point at every ordered input. If $R_i$
is least and $D_j$ is greatest, then $D_j=M_{ij}=R_i=L_9^*$. Thus,
$M_{ij}$ is both a maximum in its row and a minimum in its column.
We call such an array a \emph{magic matrix}.

We can describe a column by a short list of sums, since a term that
dominates another on the ordered cone can be dropped from the minimum.
To recover a matrix from these lists, use a sum common to strategy $i$
and cut $j$ in position $(i,j)$ whenever possible. Otherwise use a sum
from strategy $i$ that dominates a term of cut $j$. We checked that
this is possible for every pair and that every listed term of each
cut occurs in its column.

For example, the strategy $\st{nine1}$ and one of the cuts give
\[
\begin{aligned}
 R_1&=\max(s_{018},s_{036},s_{127},s_{145},s_{234}),\\
 D_j&=\min(s_{018},s_{027},s_{045},s_{135},s_{5678}).
\end{aligned}
\]
At $p=(45,43,40,36,34,33,29,27,23)$ from
Section~\ref{sec:definitions}, the common sum $p_{018}$ is $111$.
The other four sums in the row are all $110$ and the other four in
the cut are all $112$. Thus, this one strategy and this one cut
certify $L_9^*(p)=111$.

For the $258$-gate circuit we ruled out $C\ge1>R_i$ for each of the
$150$ strategies and $D_j\ge1>C$ for each of the $144$ cuts. Thus,
$\max_j D_j\le C\le\min_i R_i$ on the ordered cone.

The test inputs used in the search also suggest a way to prove lower
bounds. For every $n$ there is a finite set of rational inputs on which
computing $L_n^*$ requires exactly $r(n)$ gates, even though the answer
is $1$ at every input. Indeed, up to renaming the gates there are only
finitely many signed PL circuits with fewer than $r(n)$ gates. Each
fails somewhere and hence, by continuity, at an ordered rational input
$s\ne0$. By homogeneity it still fails at $s/L_n^*(s)$, which is
rational by~\eqref{eq:form}. Take a finite nonempty set of normalized
inputs containing one such example for each smaller circuit and write
them as the rows of a matrix. Starting with its $n$ columns,
an optimal circuit produces the column of ones in $r(n)$ coordinatewise
additions, subtractions, maxima, and minima. Any shorter computation
fails on the row chosen for it. Likewise, a matrix on which every
computation with fewer than $k$ operations fails proves $r(n)\ge k$,
even when $r(n)$ is unknown.

\section*{Development of the results and AI assistance}
The papers~\cite{BadgerSeven,BadgerEight} describe how the formulas for seven and eight squares
were found. The work reported here took place between October and December 2026. Its main
steps are dated in the text and in the catalog.

Claude Opus~5.5 and~5.6 (Anthropic) and ChatGPT Astra~6.2 and~6.3 (OpenAI) assisted in finding and
checking the formulas for $n\ge9$, the proofs that the numbers of strategies are least, and
the circuits. Claude Opus also prepared the figures and tables of this report from the
catalog data and helped write the text. I take full responsibility for the content.

\newcommand{\etalchar}[1]{$^{#1}$}
\providecommand{\href}[2]{#2}

\end{document}